\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Sharp rank thresholds for multilevel Toeplitz matrices},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[lemma]{Remark}
\newtheorem{example}[lemma]{Example}

\newcommand{\RR}{\mathbb R}

\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Sharp rank thresholds for Toeplitz matrices]{Sharp rank thresholds for multilevel Toeplitz matrices}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\begin{document}

\newcommand{\ot}{\otimes}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\RRp}{\mathbb{RP}}
\newcommand{\TT}{\mathbb T}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\Rk}{r_*}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rankone}[1]{[#1]}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\wk}{\widehat k}
\newcommand{\sm}{\setminus}

\begin{abstract}
A positive semidefinite multilevel Toeplitz matrix need not
have a positive representing measure. We determine the
smallest rank at which this failure can occur, proving the
rank conjecture of Qian and Zhang in their first preprint version. Below the threshold the
matrix has a Vandermonde decomposition of length equal to
its rank. At the threshold every failure is confined to two
coordinates of degrees at least two or three coordinates of
degrees $(a,1,1)$. The remaining coordinates are fixed atoms.

The proof uses real symmetric shifts on a Gram space. We
bound the dimension of that space from two sets of boundary
columns. When the dimension is too small, one of the shifts
has spectral projectors that preserve all the moment
identities. We also give a normal form for the three-coordinate
case and explicit rational examples at the threshold. The same
rank is optimal for detecting strictly positive polynomials
outside the associated sum-of-squares cone.
\end{abstract}
\maketitle

\section{The threshold and the active coordinates}

Let $m=(m_1,\ldots,m_k)$ be a list of positive integers.
Index rows and columns by
$\Lambda_m=\prod_{i=1}^k\{0,\ldots,m_i\}$. A Hermitian matrix
$T$ is multilevel Toeplitz if $T_{p,q}$ depends only on $p-q$.
For $\zeta\in\TT^k$ on the unit torus write
\[
       v_m(\zeta)_p=\prod_i\zeta_i^{p_i},\qquad [u]=uu^*.
\]
A positive representation means
$T=\sum_l w_l[v_m(\zeta_l)]$ with $w_l>0$. This is equivalent
to having a positive representing measure. Indeed after fixing
the diagonal, the normalized matrices obtained by integration
belong to the convex hull of a compact set in finite dimension.
Allow the empty sum for zero.

The following number uses positions in the list, so that
equal degrees at different positions may be used together.
Define
\begin{align}
 \Rk(m)=\min\big(&\{2(m_i+m_j)-2:
           i<j,\ m_i,m_j\ge2\}\nonumber\\
      &{}\cup \{2(m_i+m_j+m_l)-2:i<j<l\}\big),
      \qquad \min\varnothing=\infty .
 \label{eq:threshold}
\end{align}
For $k\ge2$ this is $r(m)$ of Qian and Zhang
\cite[Section 5.4]{QZ}.

\begin{theorem}[Sharp rank threshold]\label{thm:main}
Let $T$ be a PSD multilevel Toeplitz matrix of rank $r$.
If $r<\Rk(m)$ there is a positive representation using
exactly $r$ atoms. If $\Rk(m)<\infty$ there are matrices of
rank $\Rk(m)$ with no such representation of any length.
\end{theorem}

\begin{theorem}[Structure at first failure]\label{thm:boundary}
Suppose $T$ is a PSD multilevel Toeplitz matrix of rank
$\Rk(m)<\infty$ and has no positive
representation. After permuting coordinates it is the tensor
product of one matrix with no positive representation and a
single atom on all the remaining coordinates. The first
factor has one of the following lists of degrees.
\begin{enumerate}
\item $(a,b)$ with $a,b\ge2$ and $2a+2b-2=\Rk(m)$.
\item $(a,1,1)$ with $a\ge1$ and $2a+2=\Rk(m)$.
\end{enumerate}
The converse holds for a nonrepresentable PSD multilevel Toeplitz factor of the
indicated rank. In the real coordinates below all the shifts
of a first failure are uniquely determined on a fixed Gram
realization in a regular chart.
\end{theorem}

Qian and Zhang gave \eqref{eq:threshold}, the upper examples
at equality and several exact cases, including the
computer-assisted $(3,2,1)$ case. They proved decomposability
through rank four for $(3,2,2)$ and asked specifically about
rank five. Their general conjecture is item 4 on page 33 of
the first version of \cite{QZ}. It is the lower bound in
Theorem~\ref{thm:main}. For two coordinates of degrees at least two,
the lower bound follows from Blekherman,
Sinn and Velasco \cite[Examples 6.16 and 6.18]{BSV}.
For sharpness see \cite[Theorems 31 and 33(a)]{QZ}.
The earlier Vandermonde criterion of Yang, Xie and Stoica
\cite{YXS} requires rank below the shortest side length and
also gives uniqueness there. We make no general uniqueness
claim for the measure. We distinguish the new localization
in Theorem~\ref{thm:boundary} from the extremality and
range criterion proved conditionally in \cite[Proposition 34]{QZ}.

\begin{example}
For degrees $(3,2,2)$ the threshold is six. Every matrix of
rank at most five has a positive representation. At rank six
a failure must be the tensor product of a $(2,2)$ failure and
a fixed phase atom on the degree-three coordinate. For
$(a,b,1)$ with $a,b\ge2$, a first failure has rank $2a+2b-2$
and the singleton is always fixed. For $(a,1,1)$ the first
failure uses all three coordinates.
\end{example}

\subsection*{Interpretations}
By the moment dictionary of \cite{QZ}, the threshold is also
the smallest rank of a Toeplitz state on grouped qubits that
is not fully separable. Equivalently this determines the
Hankel index of a product of projective lines in the embedding
of multidegree $m$, using the convention of infinity when
there is no higher-rank extreme ray. We explain the latter
statement below. We do not deduce vanishing of the Koszul
cohomology groups suggested in \cite{QZ}. Our proof works
directly with finite-dimensional Gram spaces.

\section{Real coordinates and symmetric shifts}

Write $e_d(u,v)=(u^{d-p}v^p)_{p=0}^d$, and
$e_d(x)=e_d(1,x)$. The real problem is to decompose a PSD
matrix
\begin{equation}\label{eq:real}
             G_{p,q}=s_{p+q},\qquad p,q\in\Lambda_m
\end{equation}
into positive multiples of
$[\bigotimes_i e_{m_i}(u_i,v_i)]$ with each real pair
$(u_i,v_i)$ nonzero. We call \eqref{eq:real} the Hankel
identities. In each coordinate they are equivalent to the
identities that move one unit between the two indices while
remaining in the box. In particular an exchange of just that
coordinate between the two indices preserves each entry.

\begin{lemma}[Real form]\label{lem:cayley}
The real and torus problems correspond by an invertible
congruence preserving rank, representability, lengths and
tensor products over coordinates.
\end{lemma}
\begin{proof}
We recall the change of basis in \cite[Lemma 36]{QZ}.
In degree $d$ take the complex matrix sending $e_d(u,v)$ to
the vector with entries
$(u-\ii v)^{d-p}(u+\ii v)^p$. It is invertible as an
invertible substitution on binary forms. A real nonzero pair
gives the phase $(u+\ii v)/(u-\ii v)$, with a common nonzero
factor, and every phase is obtained in this way. Thus the
tensor product congruence identifies the atom projectors
up to positive scale. Over the reals these projectors span
the respective linear spaces. For the real space this follows
by independence of the monomials in each degree $2m_i$, and
for the Hermitian space by independence of the torus
characters. The two PSD sections therefore correspond, as
do their positive representations.
\end{proof}

\subsection{Choosing coordinates on the projective lines}
Write $G_{p,q}=\langle g_p,g_q\rangle$ with the $g_p$
spanning a real Euclidean space $H$ of dimension $r$.
In direction $i$ let $D_i$ be the span of the columns
$g_p$ with $p_i<m_i$. We can arrange that a symmetric
operator $A_i$ on $H$ satisfies
\begin{equation}\label{eq:shift}
       A_i g_p=g_{p+e_i}\quad(p_i<m_i),
\end{equation}
where $e_i$ in a subscript denotes an index step.
The operators need not commute on $H$.

\begin{lemma}[Regular coordinates]\label{lem:regular}
Real invertible binary changes in the individual coordinates
give \eqref{eq:shift} simultaneously. These changes preserve
the Hankel identities in both directions for any Gram
weighting $\langle Tg_p,g_q\rangle$ with $T$ symmetric.
\end{lemma}
\begin{proof}
View the column map as linear on multihomogeneous polynomials
with the monomial basis, so that the Hankel identities make
the bilinear form factor through multiplication. This property
is preserved by each binary substitution and its inverse.
Fix one direction, and let $M,N$ take the shorter coefficient
space to $H$ by multiplication by its two variables followed
by the column map. Then $M^TN=N^TM$. Except for finitely
many real $t$,
\[
                     \ker(M+tN)\subseteq\ker N.
\]
In fact for each exceptional $t$ take $u_t$ with
$Mu_t=-tNu_t$, $Nu_t\ne0$. For two different parameters
the displayed symmetry makes $Nu_t$ orthogonal to $Nu_s$.

Use the first variable plus $t$ times the second as new
first variable, retaining the second. The new pair of maps
is $M+tN,N$ up to the same invertible change on the shorter
domain. Changes on other axes only precompose both maps
by a common invertible map. Thus all shifts on the indicated
spans are well defined simultaneously. The Gram identities
make the partially defined maps symmetric on their domains.
In an orthogonal splitting into domain and its complement,
the missing off-diagonal block is fixed by transpose.
Choose any symmetric block on the complement.
\end{proof}

For two distinct coordinates $i,j$ let $W=W_{ij}$ denote
the span shortened by one in both. We have
\begin{equation}\label{eq:rectangle}
       A_i W\subset D_j,\qquad [A_i,A_j]W=0 ,
\end{equation}
where $[A,B]=AB-BA$. The statements are direct applications
of \eqref{eq:shift}. We use $W$ even if it is smaller than
$D_i\cap D_j$.

\section{Counting two boundaries}

Fix $i,j$, write $a=m_i$, $b=m_j$, $A=A_i$, $B=A_j$.
Use $g(p,q,h)$ for the columns with these two exponents and
remaining indices $h$. For a polynomial $f$ of degree at most
$a$, write $g(f,q,h)$ for the linear combination obtained by
using its coefficients in the first index. In particular
the monomial $x^p$ selects exponent $p$.

\begin{lemma}\label{lem:one}
If $\dim D_j-\dim W\ge2$, then $\dim D_j\ge2(a+1)$.
\end{lemma}
\begin{proof}
Choose a map $P:H\to\RR^2$ vanishing on $W$ with $P D_j=\RR^2$.
Then the $P g(a,q,h)$, $q<b$, span $\RR^2$.
Restrict the $a+1$ pairs of linear forms $PA^l$, $0\le l\le a$,
to $D_j$. In any relation take the largest $l$ used.
Testing on $g(a-l,q,h)$, $q<b$, kills all lower powers and
forces both coefficients at $l$ to vanish. The claim follows.
\end{proof}

\begin{lemma}[Two boundaries]\label{lem:two}
Suppose $a,b\ge2$ and
\[
       \dim D_i-\dim W\ge2,\qquad
       \dim D_j-\dim W\ge2.
\]
Then
\begin{equation}\label{eq:count}
    r\ \ge\ \operatorname{codim}_H W+2(a+b-2)
           \ \ge\ 2(a+b)-2 .
\end{equation}
At equality $r=2(a+b)-2$ both $D_i$ and $D_j$ equal $H$, and
the columns $g(0,0,h)$ span a line.
\end{lemma}
\begin{proof}
There is a single map $P:H\to\RR^2$ vanishing on $W$
such that
\begin{align*}
         &P g(a,q,h),\quad q<b,\\
         &P g(p,b,h),\quad p<a
\end{align*}
each span $\RR^2$. Indeed the determinant for a chosen
independent pair modulo $W$ on each boundary is a nonzero
polynomial in the entries of a map on $H/W$. Their product
is nonzero.

We first compress the second list. There is a polynomial $u$
of degree at most $a-2$ such that the vectors
\begin{equation}\label{eq:compress}
             P g(u,b,h),\qquad P g(xu,b,h)
\end{equation}
jointly span $\RR^2$. Choose two independent members of
the second list with smallest possible gap between their
exponents $s\le t$. If $t-s\le1$, use $u=x^{\min(s,a-2)}$.
Otherwise every projected vector at a strictly intermediate
exponent is zero. Such a vector must lie on both of the two
distinct lines. So $u=x^s+x^{t-1}$ works.

Take a basis of the annihilator $W^\circ$ in $H^*$, and
adjoin the following pairs of linear forms.
\begin{equation}\label{eq:families}
       PA^l\quad(1\le l\le a-2),\qquad
       PB^d u(A)\quad(1\le d\le b).
\end{equation}
These are linearly independent. To see this, first take the
largest $d$ present in a relation and test against
$g(p,b-d,h)$ for $p=0,1$. These vectors lie in $W$. All the
$A$ terms vanish on them since $p+l\le a-1$. After applying
$u(A)$ the first degree is still at most $a-1$. All lower
$B$ terms vanish, and the surviving pair has exactly the
readings \eqref{eq:compress}. Both its coefficients are zero.
Once the $B$ terms are gone, test the largest remaining
power $l$ on $g(a-l,q,h)$ as in Lemma~\ref{lem:one}.
This proves \eqref{eq:count}. This part of the proof only
needs the shifts on the rectangular array. It does not use
symmetry, positivity or global commutation.

At equality $\operatorname{codim}_H W=2$, so both shortened
spaces are full, and the displayed family together with the
annihilator basis spans $H^*$. All its members except the
last pair $PB^b u(A)$ vanish on $g(0,0,h)$ and $g(1,0,h)$.
Thus with $H_0=\Span\{g(0,0,h)\}$,
\[
                \dim(H_0+AH_0)\le2,\qquad
                \dim(H_0+BH_0)\le2,
\]
where the second bound follows by reversing the two roles.
If $\dim H_0=2$ both operators preserve $H_0$. Since the
whole array is obtained from $H_0$ by these operators,
this contradicts $r\ge6$. The same generation property
excludes dimension zero.
\end{proof}

\section{Spectral projections that preserve moments}

For a symmetric operator $T$ the identity in coordinate $j$
for the weighted Gram matrix
$\langle Tg_p,g_q\rangle$ means precisely
\begin{equation}\label{eq:inherited}
       \langle TA_j u,v\rangle=\langle Tu,A_j v\rangle
                         \qquad (u,v\in D_j).
\end{equation}
In particular, for a polynomial in $A_i$ the identity in
coordinate $i$ holds automatically.

\begin{lemma}\label{lem:skew}
If $\dim D_j-\dim W_{ij}\le1$ then \eqref{eq:inherited}
holds for every polynomial in $A_i$, in particular every
spectral projection associated to one distinct eigenvalue.
\end{lemma}
\begin{proof}
Write $A=A_i$, $B=A_j$, $D=D_j$ and $W=W_{ij}$.
Let $C_l=[A^l,B]$. Each $C_l$ is real skew-symmetric.
Induct on $l$ to show that its bilinear form vanishes on
$D\times D$, starting with $C_0=0$. Since
\[
                    C_{l+1}=C_l A + A^l[A,B],
\]
equation~\eqref{eq:rectangle} and the induction hypothesis
show that the new form vanishes on $W\times D$. By skew
symmetry it descends on $D\times D$ to an alternating form
on $D/W$. This space has dimension at most one, so the form
vanishes. Interpolation on the distinct real eigenvalues
gives the assertion about projections.
\end{proof}

\begin{lemma}[A direction for the split]\label{lem:choose}
If $2\le r<\Rk(m)$, some nonscalar $A_i$ has the property
that every polynomial in it preserves all the Hankel identities.
\end{lemma}
\begin{proof}
If all $A_i$ were scalar, all columns would lie on the
line through $g_0$ or be zero, impossible. Call a coordinate
repeated if its degree is at least two. Among repeated
directions with nonscalar operator choose $i$ of maximal
$\dim D_i$. If there is no such direction, choose any
nonscalar singleton.

For any other nonscalar repeated direction $j$, the choice
implies $m_i\ge2$ and $\dim D_j\le\dim D_i$. Were the
increment of $D_j$ over $W_{ij}$ at least two,
Lemma~\ref{lem:two} would contradict $r<\Rk(m)$.
Thus Lemma~\ref{lem:skew} treats every such $j$. Scalar
directions satisfy \eqref{eq:inherited} automatically.

If at least two singleton directions $j,l$ remain other
than $i$, then $r<2(m_i+1)$ by the triple $i,j,l$.
Lemma~\ref{lem:one} gives an increment at most one for
each remaining singleton, and Lemma~\ref{lem:skew} applies.
If just one remains, the weighted Gram matrix is symmetric
under total transpose and under exchanging each other
coordinate separately. Thus it also has the last exchange
symmetry, which in degree one is the entire Hankel condition.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
Use induction on rank, keeping the box fixed. The zero case
is immediate. In rank one the shifts in a regular chart
are scalar, giving an atom. In higher rank take the operator
of Lemma~\ref{lem:choose} and split $H$ into its distinct
eigenspaces. Each orthogonal projection gives a PSD Hankel
summand. The projected columns span the corresponding
eigenspace, so the ranks add to $r$ and each is strictly
smaller. Apply induction and undo the binary changes.
The length is minimal by the rank of a sum of rank-one
matrices.
\end{proof}

\begin{remark}
For multiple eigenvalues, inheritance is guaranteed for
projection onto the entire eigenspace. An arbitrary resolution into lines
need not preserve the other identities. The proof allows
a new regular chart at each subsequent split.
\end{remark}

\section{Localization at the threshold}

Here we consider PSD multilevel Toeplitz matrices and their
real Hankel counterparts at rank $r=\Rk(m)<\infty$. We call
a matrix at this rank without a positive representation a
first failure. The following consequence, in conditional
form, is due to Qian and Zhang \cite[Proposition 34]{QZ}.

\begin{proposition}\label{prop:range}
At this rank a positive representation exists if and only
if the range contains an atom vector. Equivalently, failure
occurs if and only if the space of Hermitian Toeplitz matrices
supported on the range has real dimension one. The same
holds in real Hankel coordinates with real symmetric matrices.
\end{proposition}
\begin{proof}
From an atom in the range one may subtract a positive multiple
of its projector up to the first rank drop. To see this,
restrict to the range and whiten the positive matrix there.
The lower-rank result gives a decomposition of what remains.
There is exactly one rank lost, since one rank-one projector
was subtracted. Thus a representation at this rank, whenever
one exists, can again be chosen with length equal to rank.
Conversely any decomposition supplies an atom in the range.

If the supported space has dimension larger than one, take
a nonzero trace-zero matrix in it. This is indefinite. Moving
in both directions to the first rank drop gives the original
matrix as a convex combination of lower-rank positive matrices
of the same type. Conversely a representation of rank greater
than one gives at least two independent supported projectors.
\end{proof}

This also identifies the Hankel index. An extreme ray of the
PSD Hankel section of rank greater than one cannot have a
positive representation. A first failure is extreme by
Proposition~\ref{prop:range}. The section is exactly the
dual sum-of-squares cone on the indicated product of real
projective lines, since multiplication of the indexed monomials
gives their index sums.

\subsection{Removing fixed factors}
Fix a first failure and work in a regular real chart.
If a rank-one evaluation
projector factors off, remove it. This preserves rank and
failure. A representation after removal could be tensored
with the fixed factor. Conversely a positive representation
before removal yields one after removal by taking a nonzero
positive slice in the discarded coordinate. The threshold
of the shorter list cannot decrease, and cannot increase
strictly by the lower bound. Repeat until no single atom
factors off. We call the remaining coordinates active.

We may work anew in regular coordinates after removal. Every
$A_i$ is now nonscalar, since a scalar shift makes the columns
geometric in $i$. For every $i$ some spectral summand must
violate the Hankel identities in another direction. Otherwise
the spectral split would give a positive decomposition by
the strict bound.

We will also use two facts about that split.
First, if a direction of degree $a$ has distinct eigenvalues
$\lambda_1,\ldots,\lambda_s$ with spectral projections
$P_1,\ldots,P_s$, then
\begin{equation}\label{eq:slices}
     G=\sum_{l=1}^s [e_a(\lambda_l)]\ot R_l,\qquad
     R_l=\operatorname{Gram}\big(P_l g(0,h)\big)_h.
\end{equation}
For every $0\le p\le 2a$ the matrix $\sum_l\lambda_l^p R_l$
obeys the residual Hankel identities. If $s\le 2a+1$,
Vandermonde inversion recovers each $R_l$ as a linear
combination of such matrices, impossible here.
Second, if a rank-one projector on a real tensor is
Hankel in a coordinate, the tensor factors out an evaluation
vector in that coordinate. Indeed the exchange symmetry
sets all two-by-two minors of the flattening to zero.
The single-coordinate projector is then itself Hankel.
In one direction the rank-one case of the shift argument
gives the evaluation vector, allowing the point at infinity
in the original coordinates.

\subsection{Repeated coordinates}
Suppose some active degree is at least two. Choose $i$ of
maximal $\dim D_i$ among those directions. If for some
other repeated $j$ we have $\dim D_j-\dim W_{ij}\ge2$,
then the two boundary increments are both at least two.
Hence for $a=m_i$, $b=m_j$,
\[
                 \Rk(m)=r\ge2(a+b)-2\ge\Rk(m).
\]
Lemma~\ref{lem:two} shows that $g(0,0,h)=z_h v$ for some
nonzero $v$. Applying the shifts gives
$g(p,q,h)=z_h A_i^p A_j^q v$. This factors off $[z]$
on the other coordinates. Its Hankel identities follow
by taking a nonzero diagonal block. It is therefore a single
atom, so no other active coordinates remain.

Otherwise Lemma~\ref{lem:skew} gives inheritance of every
other repeated coordinate by the spectral summands in $i$.
There must be at least two singletons since a last singleton
is automatic. There cannot be three or more, since that would
give $r=4\le2a+1$ in \eqref{eq:slices}. With exactly two,
say $j,k$, the triple bound and \eqref{eq:slices} force
\[
                   2a+2\le s\le r\le2a+2 .
\]
The summands have rank one. By the second fact above,
\[
              R_l=[\operatorname{vec}(M_l)\ot z_l],
\]
where $M_l$ is a real two-by-two matrix on the singletons
and $z_l$ is an evaluation product on the other repeated
coordinates. The defect of the singleton exchange consists
of signed copies of $(\det M_l)[z_l]$ and zero entries.
The Vandermonde matrix on the $r$ eigenvalues with rows
$0,\ldots,r-2$ has one-dimensional kernel, all of whose
nonzero vectors have full support. Applying this to each
entry of the defect shows that the matrices
$(\det M_l)[z_l]$ are proportional and nonzero. Otherwise
all identities would hold. Hence the $z_l$ are proportional,
so there are no further active coordinates.

\subsection{Only singletons}
Here $r=4$. There must be at least three coordinates.
We give the elementary argument, noting that the
three-coordinate reduction also follows from the rank-four
multipartite PPT theorem of Chen and {\DJ}okovi\'c \cite{CD}.
For the latter application use the real state \eqref{eq:real},
which is invariant under every partial transpose. A complex
product decomposition can be averaged over the individual
transposes to give one by real products, since the real
part of each local projector is PSD.

Choose any $i$ and apply \eqref{eq:slices}. There must be
four distinct eigenvalues, for otherwise all identities are
inherited by Vandermonde interpolation. Thus $R_l=[y_l]$.
We show that every other direction $j$ fails inheritance.
If the exchange in $j$ holds in all four terms then
$y_l=u_l\ot z_l$ with $u_l$ on that position. Choose another
direction $k$ whose exchange fails. Denote that exchange
minus the identity by $\Delta_k$. Its defects have the form
\[
                 [u_l]\ot\Delta_k([z_l]).
\]
By the three-row Vandermonde relation these four tensors
are all proportional and nonzero. Hence all $u_l$ are
proportional, making $j$ a fixed factor, a contradiction.

For each ordered pair $i,j$, Lemmas~\ref{lem:skew}
and~\ref{lem:one} now give $\dim D_j=4$ and
$\dim W_{ij}\le2$. Since $D_j=W_{ij}+A_iW_{ij}$,
$\dim W_{ij}=2$. Take three distinct directions $i,j,k$
and let $Z$ be the span of the columns whose exponents in
all three positions are zero. If $\dim Z=2$, then
$Z=W_{ij}=W_{ik}$. Consequently $A_kZ\subset W_{ij}=Z$
and $A_jZ\subset W_{ik}=Z$. Generating all the columns
shortened in $i$ would give $D_i=Z$, impossible.
The same generation property excludes $Z=0$. Thus
$\dim Z=1$. Applying the three shifts factors off a
rank-one matrix on all remaining coordinates, necessarily
an evaluation projector by the rank-one observation above.

\subsection{Full shortened spans}
For a surviving pair this follows from Lemma~\ref{lem:two}.
For a triple $(a,1,1)$ order the directions as $i,j,k$.
Splitting in $i$ must fail inheritance in $j$, since otherwise
$k$ follows automatically. By Lemma~\ref{lem:skew},
$\dim D_j-\dim W_{ij}\ge2$. Lemma~\ref{lem:one} gives
$\dim D_j\ge2a+2=r$ and its proof gives $a$ independent
pairs $PA_i^l$, $1\le l\le a$, restricted to $W_{ij}$. Thus $\dim W_{ij}=2a$.
The same reasoning gives $D_k=H$. A split in $j$
must fail inheritance in $i$, so
$\dim D_i-\dim W_{ij}\ge2$ as well. This yields $D_i=H$.
Fixed evaluation factors have finite affine parameters in a
regular real chart, since an infinite parameter would give
a zero column followed by a nonzero column. They have full
shortened spans too. When removing them, regularity of the
other directions is unchanged, as seen by restricting to
their zeroth entries. This proves Theorem~\ref{thm:boundary}.

\section{How to recognize and construct first failures}

The following test will be useful on both kinds of active
lists. In a real chart let $D_i=H$. The shift $A_i$ is then
unique. If $G$ has a positive representation, each $R_l$
in \eqref{eq:slices} has one as well. To prove this, realize
the columns as vectors of monomial values at the putative
atoms, with square roots of the weights attached. The column
span in that realization is isometric to $H$. An atom at
infinity in coordinate $i$ would have every shortened column
zero on its row, yet some column would be nonzero there.
Fullness excludes it. Thus the shift on the whole span
is the restriction of diagonal multiplication by the finite
values of that coordinate. The spectral projections on the
span select the corresponding sets of atoms, by polynomial
interpolation. Taking zeroth entries in $i$ proves the test.
It applies to an arbitrary number of atoms.

For an active pair in regular coordinates at the threshold,
failure is equivalent to both shortened spans being full
and the two shifts not commuting. Indeed commuting full
shifts have a simultaneous orthonormal eigenbasis and yield
a representation by applying powers to $g(0,0)$. Conversely,
in any representation, full shifts are restrictions of
commuting diagonal multiplications. Fullness for every
failure was proved above.

For $a=1$ the following is the known three-qubit construction
and normal form of Garberg, Irgens and Myrheim
\cite[Section 4.3.1]{GIM} and Qian and Zhang
\cite[Theorem 16, its proof and Proposition 18]{QZ}.
In their coordinates $x_l=(1,\lambda_l)$,
$u_l=\operatorname{vec}(M_l)$, the quadratic form on
$u_l$ is $2\det M_l$, and the span condition is simply
independence of the four $u_l$. The formula extends to all
$a\ge2$ by using a longer Vandermonde relation and a shortened
column span.

\begin{proposition}[Triple normal form]\label{prop:triple}
Let $a\ge1$ and $r=2a+2$. In a regular chart every first
failure on $(a,1,1)$ has the form
\begin{equation}\label{eq:triple}
 G=\sum_{l=1}^r [e_a(\lambda_l)\ot\operatorname{vec}(M_l)],
 \qquad
 \det M_l=\frac{\gamma}{\prod_{h\ne l}(\lambda_l-\lambda_h)}
\end{equation}
for distinct real $\lambda_l$, real two-by-two matrices $M_l$
and a common nonzero real $\gamma$. The columns
\[
          \big(\lambda_l^p(M_l)_{uv}\big)_{l=1}^r ,
      \quad 0\le p<a,\quad u,v\in\{0,1\},
\]
span $\RR^r$. Conversely any such data give a first failure,
with no other chart hypothesis needed.
\end{proposition}

\begin{proof}
A first failure cannot have a fixed factor, since all shorter
lists here have infinite threshold. The spectral split on
the first coordinate must have $r$ distinct eigenvalues,
as in \eqref{eq:slices}. Fullness gives the span condition.
The only additional relations for the two singletons are
the vanishing of $\sum_l\lambda_l^p\det M_l$ for
$0\le p\le2a$. By Lagrange interpolation the nullspace
is precisely the displayed line. If the determinants all
vanished we would have a representation.

Conversely the identities give a PSD Hankel matrix. The
span condition gives rank $r$ and the unique shift in the
first direction acts by the diagonal entries $\lambda_l$.
Each individual residual $[\operatorname{vec}(M_l)]$
violates the singleton exchange condition, so the test
at the start of this section rules out a representation.
\end{proof}

\begin{remark}
The span condition matters. For instance the diagonal
matrices $M_l=\diag(1,c_l)$ with the reciprocal derivatives
$c_l$ below satisfy the determinant equations. Their cross
blocks vanish by interpolation. The result is a sum of two
univariate moment matrices on the fixed sectors $00$ and $11$
and is representable.
\end{remark}

\subsection{Rational examples}
For distinct rational nodes $\lambda_1,\ldots,\lambda_r$ put
\[
 c_l=\frac{1}{\prod_{h\ne l}(\lambda_l-\lambda_h)},\qquad
 \sum_l c_l \lambda_l^p=
 \begin{cases}
   0&0\le p\le r-2,\\
   1&p=r-1.
 \end{cases}
\]
The identity is the leading-coefficient formula in Lagrange
interpolation. It gives the following alternative to the
upper constructions of \cite{QZ}.

\smallskip\noindent
\textit{Triple $(a,1,1)$.}
Use $r=2a+2$ and take
\[
       M_l=
       \begin{pmatrix}
          1&\lambda_l^a\\
          \lambda_l^{a+1}&\lambda_l^{2a+1}+c_l
       \end{pmatrix}.
\]
The determinant is $c_l$. The first three entries times
powers below $a$ include powers $0$ through $2a$. The last
entry, with multiplier one, pairs with $c$ to give
$1+\sum_l c_l^2$. This proves the span condition.

\smallskip\noindent
\textit{Pair $(a,b)$, $a,b\ge2$.}
Put $r=2a+2b-2$ and
\[
 \kappa=1+\max_l\frac{|\lambda_l|^{2b}}{|c_l|},\qquad
 y_l=(1,\lambda_l^2,\ldots,\lambda_l^{2(b-1)},
                       \lambda_l^{2b}+\kappa c_l)^T .
\]
Set $G=\sum_l[e_a(\lambda_l)\ot y_l]$.
For each individual $[y_l]$ the only Hankel discrepancies
compare the last entry times entry $j$, $0\le j\le b-2$,
with another product of the same index sum. Up to sign
these differences are $\kappa c_l\lambda_l^{2j}$.
The weighted sums vanish by interpolation since $2a+2b-4=r-2$.
Thus $G$ is PSD Hankel.

The shortened first-coordinate columns coming from the
first $b$ entries include every power $0,\ldots,a+2b-3$
since $a\ge2$. Choose one column for each distinct power.
These $a+2b-2$ evaluation columns are independent.
The $a$ linear functionals with rows
$(c_l\lambda_l^u)_l$, $0\le u<a$, annihilate them.
Pairing these functionals against the $a$ remaining columns
gives the positive definite matrix
\[
  \left(\sum_l c_l(\lambda_l^{2b}+\kappa c_l)
                              \lambda_l^{u+p}\right)_{0\le u,p<a}.
\]
Every weight is positive and the nodes are distinct.
Consequently all $r$ dimensions are present already in
the shortened span. The unique first shift is diagonal
at the nodes, and none of the rank-one residuals is Hankel.
This proves nonrepresentability.

Every minimizing triple in \eqref{eq:threshold} has at least
two singletons, since otherwise a pair in it gives a smaller
value. Thus the two constructions cover all finite thresholds
by tensoring with rational fixed atoms. Lemma~\ref{lem:cayley} gives
the complex Toeplitz versions over $\mathbb Q(\ii)$.
This finishes the upper bound in Theorem~\ref{thm:main}.

\begin{remark}
These examples require only the first shift in the displayed
coordinates. For instance in the pair construction,
$g(2,b-2)=g(0,b-1)$, but the two successors in the second
direction differ by the nonzero vector $(\kappa c_l)_l$ up to
sign. In the triple example $g(a,0,0)=g(0,0,1)$ with unequal
successors in the second direction. One must first regularize
to apply the full-shift conclusions simultaneously.
\end{remark}

\section{A strict separator with a rational margin}\label{sec:dual}

For the two rational constructions just given, one can certify a strictly positive
polynomial outside a specified sum-of-squares cone using
only rational matrix operations. We give the constants since
the mere absence of an atom in a range would otherwise give
a margin only by compactness. Work first on an active list.
Let $V$ be the real matrix whose $l$th column is
$e_a(\lambda_l)\ot y_l$, with $y_l=\operatorname{vec}(M_l)$
in the triple case. Let $V_0$ delete rows with first exponent $a$,
and put $G=VV^T$. The previous section gives full column rank
already in $V_0$.

For a pair set $q(y)=y_0y_b-y_1y_{b-1}$, and for a triple
set $q(\operatorname{vec}M)=\det M$. Define
\begin{align*}
 d&=\min_l\frac{|q(y_l)|}{\|y_l\|^2},&
 L&=\max_l|\lambda_l|,&
 s&=\min_{i\ne j}|\lambda_i-\lambda_j|,\\
 K&=4(1+L)\max(1,1/s),&
 B&=2+8K^2\,\tr(V^TV)\,\tr((V_0^TV_0)^{-1}),&
 \eta&=\frac{d^2}{32B}.
\end{align*}
In particular $d,\eta>0$. Write
\[
         P=I-V(V^TV)^{-1}V^T,\qquad H=P-\eta I .
\]

\begin{proposition}\label{prop:margin}
For every real evaluation product $x$ of these degrees,
\[
             x^T Hx\ \ge\ \eta\|x\|^2,\qquad
             \tr(HG)=-\eta\tr(G)<0.
\]
Thus $x^THx$ is not a sum of squares of real polynomials,
even with unrestricted degrees. If $F$ is the matrix of Lemma~\ref{lem:cayley},
the polynomial $v_m(\zeta)^*F^{-*}HF^{-1}v_m(\zeta)$ is
at least $\eta\,2^{-\sum_i m_i}$ on the unit torus and is
not a sum of squared moduli of analytic polynomials supported
on $\Lambda_m$.
\end{proposition}
\begin{proof}
Normalize $x$ to length one and take unit first binary
parameters $(u,v)$. Write $x=Vz+e$ by orthogonal projection,
so $\|e\|=\epsilon=\|Px\|$. Denote by subscripts $0,1$
the first-coordinate rows at consecutive exponents
$0,\ldots,a-1$ and $1,\ldots,a$. Since $u x_1=v x_0$,
\[
    \|V_0\diag(u\lambda_l-v)z\|
             =\|v e_0-u e_1\|\le2\epsilon.
\]
With at most one exception, $|u\lambda_l-v|\ge1/K$.
Indeed if $|u|\le1/(2(1+L))$ then $|v|\ge\sqrt3/2$
and $|u\lambda_l|\le1/2$. Otherwise distinct $u\lambda_l$
are separated by at least $2/K$. Choose $j$ to be the
possible exception or any index if none. Inverting on the
column space gives
\[
     \sum_{l\ne j}|z_l|^2
        \le4K^2\epsilon^2\tr((V_0^TV_0)^{-1}).
\]
Hence the squared distance of $x$ to the line through column
$j$ is at most $B\epsilon^2$, using $\|V\|_{\rm op}^2\le
\tr(V^TV)$ and $(a'+b')^2\le2(a'^2+b'^2)$.

The same distance is at least the distance of the unit vector
$y_j/\|y_j\|$ to the line through the residual factor of $x$.
This follows by multiplying the absolute inner products of
the two unit factors. The latter line consists of zeros of
$q$. On the unit ball $q$ is $4$-Lipschitz by expanding its
two products. Projecting the unit vector onto that line
therefore gives a distance at least $d/4$. Thus
$\epsilon^2\ge d^2/(16B)=2\eta$. This proves the lower
bound, and $PV=0$ gives the trace.

Any real polynomial squares summing to the given multiform
would have factors of degree $m_i$ in each pair $i$.
To see this, scale just that pair by an indeterminate.
The highest powers among the factors contribute a nonzero
sum of squares at twice the maximum exponent. Likewise
for the lowest powers, after ignoring zero factors.
The target has only exponent $2m_i$, forcing both extrema to
equal $m_i$. This works independently for every pair.
A sum of squares in the indicated degrees would give a
PSD Gram matrix with identical polynomial, hence the same
pairing with every Hankel matrix by collecting index sums.
This contradicts the negative pairing. For the torus take
unit real binary parameters in each coordinate. The image
under $F$ differs from $v_m(\zeta)$ by a unit scalar, and
the norm squared of the real product is at least
$2^{-\sum_i m_i}$ by retaining a largest endpoint in each
factor. A squared-modulus representation in the box would
give a PSD Gram matrix with the same pairing against
$FGF^*$ by collecting index differences, again a contradiction.
\end{proof}

To include the other coordinates in a larger list, use the
same torus polynomial independent of them. Setting the
extra phases to one would restrict any box representation
to the active box. In the real version multiply by the
squared norms of the extra evaluation factors and specialize
their parameters to $(1,0)$ for the same conclusion.
The separating test extends by tensoring with the
corresponding atoms. Conversely every PSD Toeplitz matrix
of rank below the threshold is nonnegative as a functional
on every nonnegative polynomial in this frequency space,
by Theorem~\ref{thm:main}. Thus the minimum rank of a test
separating even a \emph{strictly} positive polynomial from
the box sum-of-squares cone is exactly \eqref{eq:threshold}.
The support restriction on analytic factors applies to the
torus assertion. With unrestricted degrees, every strictly
positive trigonometric polynomial is a finite sum of
analytic squared moduli \cite[Theorem 5.1]{DR}. The real
statement excludes polynomial squares of arbitrary degrees.

\section{Limits and checks}

The proofs determine the first rank and the coordinates that
can support a first failure. Above that rank no such restriction
is claimed. The proof of the lower bound needs an appropriate
choice of shift. For example a larger degree by itself does
not imply that its shortened span has maximal dimension.

The strict bound and sharpness constructions in real and
complex coordinates have been proved in Lean for a finite
index type. In that formulation one splits
off a single nontrivial spectral projector and its complement
and inducts on the Gram dimension. The real coordinate change
preserves the projected identities, so each branch may use
its original indices. The dimension proof uses the two-monomial
compression above. The proof of the real polynomial statement uses the full
polynomial ring and also certifies that possible squares
would have to have the specified multidegree.
The active-coordinate classification at equality, the detailed
three-coordinate normal form and the explicit rational margin
rely on written proofs. The accompanying Lean~4.33.1 project
uses compactness for the existence of strict separation.
The supporting computations check examples of the sharpness
constructions and their separation certificates.

\paragraph{Disclosure.}
OpenAI Codex contributed extensively to the mathematical arguments,
formalization, computation and writing. This preprint is primarily
AI-generated and has not undergone human review.

\end{document}